\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx,etoolbox,float}
\usepackage[dvipsnames,table]{xcolor}
\usepackage{xurl}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Diag}{\operatorname{Diag}}
\allowdisplaybreaks[2]
\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}

\title[The Straub--Zudilin diagonal conjecture]{The Straub--Zudilin conjecture for symmetric rational diagonals}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={The Straub--Zudilin conjecture for symmetric rational diagonals}}

\begin{document}
\begin{abstract}
We prove Conjecture 3.3 of Straub and Zudilin. For $a>1$ all diagonal coefficients of $(1-e_1+ae_2-be_3)^{-1}$ are positive exactly when $b\ge a^3$. The $e_i$ are elementary symmetric polynomials in three variables. A positive integral expansion compares the interior with the boundary and applies to every real circulant of order three whose positive real eigenvalue dominates the conjugate pair in modulus. Combining it with the Askey--Gasper theorem gives the exact diagonal region for every $a\ge0$. In this range we also determine when positivity extends to all coefficients and give a binomial formula for the coefficient polynomials in Straub and Zudilin's Example 3.1.
\end{abstract}
\maketitle

\section{Statement}

Write $e_j=e_j(x,y,z)$ for the elementary symmetric polynomials, and set
\[
 Q_{a,b}=1-e_1+a e_2-b e_3,
 \qquad d_n(a,b)=[x^ny^nz^n]Q_{a,b}^{-1}.
\]
The parameter $b$ in this note has the opposite sign from the cubic
parameter in Straub--Zudilin \cite{SZ}.

\begin{theorem}\label{thm:main}
For every real $a\geq1$, $b\geq a^3$, and integer $n\geq0$,
\[
 d_n(a,b)>0.
\]
\end{theorem}

\begin{corollary}\label{cor:equivalence}
For every real $a\geq1$ and $b\in\mathbb R$, the following conditions
are equivalent:
\[
 \bigl(d_n(a,b)\geq0\text{ for all }n\bigr)
 \quad\Longleftrightarrow\quad
 \bigl(d_n(a,b)>0\text{ for all }n\bigr)
 \quad\Longleftrightarrow\quad b\geq a^3.
\]
\end{corollary}

\begin{proof}
Theorem~\ref{thm:main} gives strict positivity when $b\geq a^3$.
If $b<a^3$, Theorem~7 of Baryshnikov--Melczer--Pemantle--Straub
\cite{BMPS}, after replacing their cubic parameter by $-b$, states that
the diagonal sequence has infinitely many positive and negative terms.
This rules out nonnegativity.
\end{proof}

\section{Hypergeometric source identity and its boundary}

For a formal series $f(x,y,z)$, define
$\Diag f(t)=\sum_{n\geq0}[x^ny^nz^n]f\,t^n$.
Let $H_\alpha(w)={}_2F_1(\alpha,1-\alpha;1;w)$.

\begin{lemma}\label{lem:source}
For arbitrary $p,q,d$, put
\[
 C=1-dt,\qquad
 S=t\bigl((q^3-pqd)t+pq-p^3\bigr).
\]
Then the following is an identity of formal power series:
\begin{equation}\label{eq:source}
 \Diag\frac1{1-p e_1+q e_2-d e_3}
 =\frac1C H_{1/3}\!\left(-\frac{27S}{C^3}\right).
\end{equation}
\end{lemma}

\begin{proof}
First set $p=1$. Substitute $z=t/(xy)$ and take the constant
term in $y$ by the binomial series. This leaves the residue in $x$ of
$dx/\sqrt P$, where
\[
 P=(-dtx+qt-x^2+x)^2-4(qx^2-x)(qtx-t),
 \qquad \sqrt{P(x,0)}=x(1-x).
\]
We give the differential reduction explicitly. Primes denote
$t$-derivatives. Put $w=-27S/C^3$ and
\begin{align*}
 a&=w(1-w)w',&
 b&=(1-2w)(w')^2-w(1-w)w'',&
 c&=-2(w')^3/9,\\
 L_2&=Ca,& L_1&=Cb+2C'a,& L_0&=Cc+C'b.
\end{align*}
The hypergeometric equation gives
$(L_2\partial_t^2+L_1\partial_t+L_0)(H_{1/3}(w)/C)=0$.
To check the same equation for the residue, let
\[
 T=4L_0 P^2-2L_1PP_t+L_2(3P_t^2-2PP_{tt}).
\]
Write $p_i=[x^i]P$ and $T_i=[x^i]T$, taking missing coefficients as zero.
The following short elimination gives $T=4R_xP-6RP_x$.
Start with $r_0=u$. For $i=0,\ldots,8$ form
\[
 B_i=T_i-\sum_{j=\max(0,i-3)}^{\min(i,6)}
       (4j-6(i+1-j))p_{i+1-j}r_j .
\]
For $i<6$ set $r_{i+1}=B_i/(4(i+1)p_0)$.
At $i=6$ set $u=-B_6(0)/[u]B_6$ in all seven entries.
Substitution gives $B_7=B_8=0$; these are polynomial checks after
multiplication of the three $L_i$ by $C^{12}$ and clearing denominators.
Equivalently one can check $B_i(0)[u]B_6-B_6(0)[u]B_i=0$ for $i=7,8$
before substituting $u$. The pivot is nonzero over $\mathbb Q(q,d,t)$.
With $R=\sum_{j=0}^6 r_jx^j$ this compares every coefficient, since
the degree-nine terms cancel. Division by $4P^{5/2}$ now gives the
$x$-derivative of $R/P^{3/2}$, whose residue vanishes.

At $t=0$ the leading terms of $L_2,L_1$ are $w'(0)^2t,w'(0)^2$,
respectively. The coefficient of the next unknown at step $n\ge1$
is $n^2w'(0)^2$, so the common constant term one determines the series
over $\mathbb Q(q,d)$. Polynomiality of each coefficient removes the
genericity restriction. Scaling the variables by $p$ gives the general
identity for $p\ne0$ and polynomiality again gives $p=0$.
\end{proof}

\begin{lemma}\label{lem:boundary}
For $0<\alpha<1$ and $0\leq u\leq4$, every coefficient of
\begin{equation}\label{eq:boundary}
 B_\alpha(t,u)=\frac1{1-t}
 H_\alpha\!\left(-\frac{ut}{(1-t)^2}\right)
\end{equation}
is nonnegative.  If $\alpha\ne1/2$, every coefficient is strictly
positive.
\end{lemma}

\begin{proof}
For $\zeta=(u+i\sqrt{u(4-u)})/2$, the beta-integral bilinear identity gives
\[
 [t^n]B_\alpha(t,u)
 =\left|{}_2F_1(-n,\alpha;1;\zeta)\right|^2.
\]
One direct proof writes
${}_2F_1(-n,\alpha;1;z)=\mathbb E(1-zU)^n$ for a beta random variable
$U$ with parameters $(\alpha,1-\alpha)$, sums the geometric series for
two independent copies, and uses
$\zeta+\overline\zeta=\zeta\overline\zeta=u$.

Strictness follows from the positive moment measure.  Put
$\delta=|\alpha-1/2|$ and $\alpha_0=1/2-\delta$.
When $\delta>0$, the probability measure
\begin{align*}
 d\mu_\alpha(s)={}&\cos(\pi\delta)\,\delta_1(ds)\\
 &+\cos(\pi\delta)\delta^2s^{\alpha_0-1}
 {}_2F_1(1-\delta,1-\delta;2;1-s)\,ds\qquad(0<s<1)
\end{align*}
has moments $(\alpha)_k(1-\alpha)_k/(1/2)_k^2$ by Gauss summation
and a beta integral.  Termwise application to the terminating Clausen
identity gives
\[
 [t^n]B_\alpha(t,u)
 =\int_0^1P_n\!\left(\sqrt{1-us/4}\right)^2\,d\mu_\alpha(s)>0.
\]
For $u>0$, the integrand is the square of a nonzero polynomial on a
nontrivial interval, and the density is strictly positive.  For $u=0$,
the value is $1$.  At $\alpha=1/2$ the measure is $\delta_1$, which
still proves nonnegativity.
\end{proof}

\begin{research}
For $a>1$, what is the scaling limit of the first negative diagonal index as $b$ approaches $a^3$ from below, and how does that limit change near $a=1$?
\end{research}

\section{A positive connection from the boundary to the interior}

For $A\geq1$ and $0\leq u\leq4$, write $s=2-u$ and define
\begin{equation}\label{eq:Phi}
 \Phi_A(t,u)=
 \frac{t\bigl(A^3-3A+s-(A^3s+1-3A^2)t\bigr)}{(1-At)^3},
 \qquad
 G_\alpha(A;t,u)=\frac1{1-At}H_\alpha(\Phi_A(t,u)).
\end{equation}

\begin{theorem}\label{thm:connection}
For $A\geq1$, $0\leq u\leq4$, and $0<\alpha<1$, every coefficient
of $G_\alpha(A;t,u)$ is nonnegative.  Every coefficient is strictly
positive if $A>1$ or $\alpha\ne1/2$.
\end{theorem}

\begin{proof}
Put
\[
 w=-\frac{ut}{(1-t)^2},\qquad C=1-At,
 \qquad
 L=\frac{(A-1)^2t\bigl((A+2)-(2A+1)t\bigr)}{C^3}.
\]
Direct polynomial simplification gives
\begin{equation}\label{eq:argument}
 \Phi_A=w+L(1-w).
\end{equation}
Equivalently,
\[
 1-\Phi_A
 =\frac{(1-A^3t)(1-t)^2}{(1-At)^3}(1-w).
\]
The essential positivity factorization is
\begin{equation}\label{eq:Lpositive}
 L=(A-1)^2\left(\frac{(A+2)t}{C^2}
 +\frac{(A^2-1)t^2}{C^3}\right).
\end{equation}
Hence $L$ has nonnegative coefficients as a series in $t$ and has zero
constant term.

Let $\beta=1-\alpha$.  The derivative formula for the hypergeometric
series and Euler's transformation give, for every integer $k\geq0$,
\begin{align*}
 H_\alpha^{(k)}(w)
 &=\frac{(\alpha)_k(\beta)_k}{k!}
 {}_2F_1(\alpha+k,\beta+k;k+1;w)\\
 &=\frac{(\alpha)_k(\beta)_k}{k!}(1-w)^{-k}
 {}_2F_1(\alpha,\beta;k+1;w).
\end{align*}
Here the Euler exponent is $k+1-(\alpha+\beta+2k)=-k$;
its transformed numerator parameters are $\beta,\alpha$.
Taylor expansion at $w$ therefore proves the exact formal identity
\begin{equation}\label{eq:positive-connection}
 H_\alpha(w+L(1-w))
 =\sum_{k\geq0}\frac{(\alpha)_k(\beta)_k}{(k!)^2}
 L^k\,{}_2F_1(\alpha,\beta;k+1;w).
\end{equation}
This composition is valid formally because $w=O(t)$ and $L=O(t)$;
every coefficient receives contributions from finitely many $k$.

For $k\geq1$, the beta integral gives
\begin{equation}\label{eq:beta-mixture}
 \frac1{1-t}{}_2F_1(\alpha,\beta;k+1;w)
 =k\int_0^1(1-v)^{k-1}B_\alpha(t,vu)\,dv.
\end{equation}
This identity can be checked coefficientwise from
$k\int_0^1v^j(1-v)^{k-1}dv=j!k!/(j+k)!$.
Since $0\leq vu\leq4$, Lemma~\ref{lem:boundary} makes every coefficient
of this integral nonnegative.  For $k=0$, the corresponding series is
exactly $B_\alpha(t,u)$.

Multiplying \eqref{eq:positive-connection} by $C^{-1}$ expresses
$G_\alpha$ as a sum of products of the nonnegative scalar
$(\alpha)_k(\beta)_k/(k!)^2$, the coefficientwise nonnegative series
$L^k$, the ratio
\[
 \frac{1-t}{1-At}=1+\frac{(A-1)t}{1-At},
\]
and the nonnegative series in \eqref{eq:beta-mixture} or its $k=0$
counterpart.  This proves coefficientwise nonnegativity.
If $\alpha\ne1/2$, the $k=0$ term is already strictly positive in
every degree.  If $A>1$, the ratio has strictly positive coefficients
in every positive degree and $B_\alpha$ has constant term $1$, which
again makes the $k=0$ term strictly positive.  The degree-zero
coefficient is always $1$.
\end{proof}

\begin{proposition}\label{prop:deformation}
Fix $0<\alpha<1$, $0\leq u\leq4$, and $n\geq1$.
The polynomial
\[
 [t^n]G_\alpha(1+h;t,u)=\sum_{j=0}^{3n}c_{n,j}(\alpha,u)h^j
\]
has $c_{n,j}(\alpha,u)>0$ for every $1\leq j\leq3n$.
Its constant coefficient is nonnegative, and is strictly positive
if $\alpha\ne1/2$.
\end{proposition}

\begin{proof}
In \eqref{eq:Lpositive}, substitute $A=1+h$.
Both $L$ and $(1-t)/(1-At)$ have nonnegative coefficients jointly
in $h,t$.  The beta mixtures are independent of $h$ and have
constant term $1$, so the preceding proof gives nonnegative
coefficients jointly in $h,t$.

For $k=0$, retaining only the constant term of the boundary series
gives the lower bound supplied by
\[
 \frac{1-t}{1-(1+h)t}
 =1+\frac{ht}{1-(1+h)t}.
\]
Its coefficient of $t^n$ is $h(1+h)^{n-1}$, which is strictly
positive in each $h$-degree from $1$ through $n$.
For $1\leq k\leq n$, retain the constant term of the beta mixture
and only the first summand of \eqref{eq:Lpositive} in $L^k$.
Apart from the strictly positive scalar
$(\alpha)_k(1-\alpha)_k/(k!)^2$, this gives
\[
 h^{2k}(3+h)^kt^k
 \frac{1-t}{(1-(1+h)t)^{2k+1}}.
\]
The last factor can be written as
\[
 (1-t)^{-2k}
 \left(1-\frac{ht}{1-t}\right)^{-2k-1}.
\]
Its coefficient of $t^{n-k}$ has strictly positive coefficients
in all $h$-degrees $0,\ldots,n-k$.
Thus the retained contribution is strictly positive in all degrees
$2k,\ldots,n+2k$.  These intervals, together with $1,\ldots,n$,
cover $1,\ldots,3n$.

For completeness, write the numerator of $\Phi_A$ as $tN_1-t^2N_2$,
where $N_1,N_2$ each have degree at most three in $A$.
In the term $C^{-1}\Phi_A^k$, selecting $j$ factors from $-t^2N_2$
leaves the power $t^{k+j}$ and the denominator $C^{3k+1}$.
Its coefficient of $t^n$ therefore has degree at most
$3k+n-k-j\leq3n$ in $A$, proving the asserted degree bound.
The constant coefficient is the boundary coefficient from
Lemma~\ref{lem:boundary}.
\end{proof}

The empirically nonnegative connection coefficients in the separate
boundary-polynomial basis remain an additional conjectural refinement;
the proof uses the positive integral expansion above.

\section{Circulant matrices and the original parameters}

For a real circulant matrix $K$ of order three, write its eigenvalues
as $\lambda_0,\lambda,\overline\lambda$, where $\lambda_0$ is its
real row-sum eigenvalue.  If these eigenvalues are
$A,e^{i\theta},e^{-i\theta}$, then
\[
 \det(I-\operatorname{diag}(x,y,z)K)
 =1-p e_1+q e_2-A e_3,
 \quad p=\frac{A+2\cos\theta}{3},\quad
 q=\frac{1+2A\cos\theta}{3}.
\]
Put $s=2\cos(3\theta)$ and $u=2-s$.  Newton's identities give
\[
 27(pq-p^3)=3A-A^3-s,
 \qquad 27(q^3-pqA)=A^3s+1-3A^2.
\]
Lemma~\ref{lem:source} therefore identifies its diagonal series with
$G_{1/3}(A;t,u)$.  Theorem~\ref{thm:connection} proves:

\begin{corollary}\label{cor:circulant}
Let $K$ be a real circulant matrix of order three with eigenvalues
$\lambda_0,\lambda,\overline\lambda$, and suppose
$\lambda_0\geq|\lambda|$ and $\lambda_0>0$.
Every diagonal coefficient of
$\det(I-\operatorname{diag}(x,y,z)K)^{-1}$ is strictly positive.
No entrywise nonnegativity or positive semidefiniteness hypothesis on
$K$ is required.
\end{corollary}

\begin{proof}
If $\rho=|\lambda|>0$, scale $K$ by $\rho$, put
$A=\lambda_0/\rho\geq1$, and use the preceding calculation.
The original degree-$n$ diagonal coefficient is $\rho^{3n}$ times
the normalized one.  If $\lambda=0$, then
$K=(\lambda_0/3)\boldsymbol1\boldsymbol1^T$, and the diagonal
coefficient is $(\lambda_0/3)^{3n}(3n)!/(n!)^3>0$.
\end{proof}

MacMahon's master theorem gives a further equivalent formulation.
If $J_n$ is the $n\times n$ all-ones matrix and $\operatorname{per}$
denotes the permanent, then
\[
 [x^ny^nz^n]\det(I-\operatorname{diag}(x,y,z)K)^{-1}
 =\frac{\operatorname{per}(K\otimes J_n)}{(n!)^3}.
\]
Consequently, under the hypotheses of Corollary~\ref{cor:circulant},
$\operatorname{per}(K\otimes J_n)>0$ for every integer $n\geq1$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First let $a>1$ and $b\geq a^3$.  The polynomial
\[
 f(\lambda)=\lambda^3-3\lambda^2+3a\lambda-b
\]
has strictly positive derivative
$f'(\lambda)=3((\lambda-1)^2+a-1)$ on the real line.
It consequently has one real root $\lambda_0$ and a nonreal conjugate
pair $\lambda,\overline\lambda$.
Since $f(a)=a^3-b\leq0$, one has $\lambda_0\geq a>0$.
Writing $\rho=|\lambda|$, Vieta's identities give
\[
 \rho^2=\frac b{\lambda_0},\qquad
 \lambda_0^3-b=3\lambda_0(\lambda_0-a)\geq0.
\]
Thus $\lambda_0\geq\rho$.
The real circulant matrix having these eigenvalues has diagonal
entries $1$, all principal minors of size two equal to $a$, and
determinant $b$.  Therefore its determinant polynomial is exactly
$Q_{a,b}$.  Corollary~\ref{cor:circulant} proves the claim.

For $a=1$, expansion of
$Q_{1,b}=(1-x)(1-y)(1-z)-(b-1)xyz$ gives the direct identity
\[
 d_n(1,b)=\sum_{k=0}^n\binom nk^3(b-1)^k>0
 \qquad(b\geq1).
\]
The constant term of this polynomial in $b-1$ is $1$.
\end{proof}

\section{The sign convention and the positivity region}

Conjecture 3.3 of \cite{SZ} uses the denominator
$1-e_1+a e_2+b_{\rm SZ}e_3$ and predicts diagonal positivity for
$a>1$ exactly when $b_{\rm SZ}\leq-a^3$.  Theorem~\ref{thm:main}
proves the full sufficiency direction, including equality, in the
equivalent convention $b=-b_{\rm SZ}\geq a^3$.
The reverse direction follows from the known sign-changing asymptotics
outside that region in Theorem~7 of \cite{BMPS}, giving the explicit
equivalence in Corollary~\ref{cor:equivalence}.

\begin{theorem}[The nonnegative half-plane]\label{thm:half}
For $a\ge0$, set
\[
 B(a)=\begin{cases}
 3a-2-2(1-a)^{3/2},&0\le a\le1,\\
 a^3,&a\ge1.
 \end{cases}
\]
All diagonal coefficients are strictly positive exactly for $b\ge B(a)$.
All multivariate coefficients are strictly positive exactly for
$0\le a\le1$ and $b\ge B(a)$. Both regions are unchanged if strict
positivity is replaced by nonnegativity.
\end{theorem}
\begin{proof}
Below $B(a)$ the sign changes follow from \cite[Theorem~7]{BMPS}.
For $a>1$ use Corollary~\ref{cor:equivalence} on the diagonal.
For the full series, setting $z=0$ gives
$[x^ny](1-x-y+axy)^{-1}=1+n(1-a)$, eventually negative.
At $a=1$, $Q_{1,1}=\prod(1-x_i)$.

For $0\le a<1$, use the Askey--Gasper positivity theorem
\cite[Section~1]{SZ} for $H=(1-e_1+4e_3)^{-1}=\sum_\nu h_\nu x^\nu$.
The substitution $y_i=x_i/(1-\lambda x_i)$ gives
\[
 \frac{H(y)}{\prod_i(1-\lambda x_i)}
 =\frac1{1-(1+\lambda)e_1+\lambda(\lambda+2)e_2
                  -(\lambda-1)(\lambda+2)^2 e_3}.
\]
Its coefficient at $x^\nu$ is
\[
 \sum_{0\le\mu\le\nu} h_\mu
       \prod_i\binom{\nu_i}{\mu_i}\lambda^{|\nu|-|\mu|}.
\]
Every power from zero through $|\nu|$ has a strictly positive
coefficient. This proves the polynomial assertion in
\cite[Example~3.1, equation~(11)]{SZ}. Now put $s=\sqrt{1-a}$,
$\lambda=s^{-1}-1$ and replace $x$ by $sx$. The denominator is
$Q_{a,B(a)}$. Finally, for $b\ge B(a)$ use the formal expansion
\[
 Q_{a,b}^{-1}=\sum_{j\ge0}(b-B(a))^j e_3^j Q_{a,B(a)}^{-j-1}.
\]
The term $j=0$ supplies strict positivity throughout $0\le a\le1$.
\end{proof}

\begin{research}
Which symmetric multiaffine denominators in four variables admit a positive integral comparison between an entire parameter region and its boundary?
\end{research}

\end{document}